\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=26mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype,xcolor,fancyhdr,url}
\definecolor{sea}{HTML}{005F77}
\definecolor{ink}{HTML}{162F48}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\R}{\mathbb R}
\newcommand{\sect}[1]{\section{\color{ink}#1}}
\newcommand{\sub}[1]{\subsection{\color{sea}#1}}

\begin{document}
{\LARGE\bfseries\color{ink} Optimal interval shifts at a quadratic minimum\\[3pt]
{\Large An endpoint formula and a conditional Gaussian application}\par}
\medskip
{\large Atsuo Sadahiro}\hfill{\small\color{sea}v1.0.0}
\par\medskip
{\small\textbf{Abstract.}
A table of $n$ translations must place a common interval inside every member of an ordered family, with a separate table lookup for each measurement. For $C^4$ endpoints with positive derivatives and a unique nondegenerate interior width minimum, under the width and shift conditions of Section 2, we reduce the optimal loss to an exact iteration threshold. We obtain
$\delta_n=K^2 n^{-2}+2K^2\Phi n^{-3}+o(n^{-3})$.
A regularized integral and two absolutely convergent endpoint sums determine $\Phi$. We characterize existence of a finite second coefficient for $C^3$ endpoints by an improper integral. For $C^2$ endpoints with a square integrability condition we give a weighted test and two counterexamples to the unrestricted use of the ordinary integral. Assuming explicit bounds for a Gaussian six-atom support region, we give uniform finite errors and certify that a reference path requires exactly 132 and 27,503 shifts at losses $10^{-6}$ and $10^{-10}$, respectively.\par}
\sect{The resource being counted}
A device has a nominal setting interval $(l,l+W]$. After a measurement $s$, the device adds a single shift to every setting. If the admissible interval is $(a(s),b(s)]$, then the adjusted left endpoint must belong to
\[
                 I_s(W)=[a(s),b(s)-W].
\]
A shared table of shifts with an index of $m$ bits allows at most $2^m$ adjusted endpoints. A fixed $W$ is feasible precisely when the chosen endpoints meet every $I_s(W)$ and fit the shift budget. The criterion measures lost \emph{setting width}. The observation used for statistical estimation is available at full precision.

\begin{center}
\includegraphics[width=.94\linewidth]{width.pdf}
\end{center}
{\small\textbf{Figure 1.} Reference path of Section~\ref{sec:application}. The horizontal coordinate is $10^6s$. The upper curve uses the supplied boundary polynomials. Each lower tick marks a cell boundary in a feasible 132-level policy. Short cells accumulate near the minimum. The plotted samples play no role in verification.}

\newpage
\sect{A continuous family of intervals}
Assume $a,b$ are $C^4$ on $[-S,S]$ with $a',b'>0$. Write
\[
 w=b-a,\qquad D=\min w,\qquad \operatorname{osc}a=a(S)-a(-S).
\]
Suppose $D>\operatorname{osc}a$ and $2B_0\ge\operatorname{osc}a$, where $B_0$ bounds the absolute shift. The nominal left endpoint is free. Every table of adjusted left endpoints in the range of $a$ is realizable by centering its extremes. Using the value $a(s)$ gives width $D$, which no table can exceed. We allow jumps in the selection of the index.

For loss $0<e<D$ let $N(e)$ be the minimum table size for $W=D-e$. Introduce the new coordinate and its terminal value
\[
 t=b(s)-b(-S),\qquad T=b(S)-b(-S).
\]
In this coordinate put $h(t)=w(s)-D$, $q_e(t)=e+h(t)$ and $f_e(t)=t-q_e(t)$. Since $f'_e=a'/b'>0$, the map preserves order.

\begin{lemma}[Passage threshold]\label{lem:hit}
Suppose $w$ has a unique interior minimizer $s_*$. Start at $T$ and iterate $f_e$ until the first nonpositive iterate. The number of iterations is $N(e)$. For each $n\ge1$, the optimal loss $\delta_n$ for at most $n$ shifts is the unique $e$ for which the $n$th iterate equals zero.
\end{lemma}
\begin{proof}
At the right endpoint of the remaining closed interval, choose its smallest allowed endpoint $a(s)$. It serves all measurements down to $b^{-1}(\max\{b(-S),a(s)+D-e\})$. The new coordinate of the unclipped cutoff, when in range, is $f_e(t)$. The decrease is at least $e$, so the construction terminates. At each step we include the cutoff in the next closed interval as well. This convention avoids taking a maximum of an open set. Either adjacent shift works at the cutoff.

If the procedure takes $n$ steps, increase $e$ slightly to $e'$ so that the first $n$ starting coordinates remain positive. For successive starts the upper endpoint of the later interval at the \emph{original} loss is smaller than the lower endpoint of the earlier one by $e'-e$. Monotonicity gives $n$ pairwise disjoint closed intervals. Each requires a distinct table entry.

Extend $h$ constantly to negative coordinates. Then $f_e^n(T)$ is continuous and strictly decreasing in $e$. It is positive at zero since $t_*=b(s_*)-b(-S)$ is fixed and the map is increasing. In fact
\[
 f_e(T)=a(S)-b(-S)+D-e=\operatorname{osc}a-h(0)-e.
\]
Thus the first iterate vanishes at $e_1=\operatorname{osc}a-h(0)$, with $0<e_1<D$ since $f_0(T)>t_*>0$. All further iterates at $e_1$ are negative. There is a unique root, and all preceding iterates are positive there. A step reduces the coordinate by at least $e$, so $\delta_n\le T/n$. Thus $\delta_n\downarrow0$ and $N(e)=n$ on $[\delta_n,\delta_{n-1})$, with the evident convention for $n=1$.
\end{proof}

For finite families, Gallai's interval theorem equates piercing and packing numbers \cite{Zerbib}. Here the iteration also identifies the exact loss at each change in the integer count.

\newpage
\sect{A second term at fixed table size}
\begin{theorem}\label{th:phase}
Under the assumptions of Lemma~\ref{lem:hit}, assume $w''(s_*)>0$. Define
\[
 K=\pi b'(s_*)\sqrt{2/w''(s_*)}.
\]
There exists a finite $\Phi$ such that
\begin{align}
 n-K/\sqrt{\delta_n}&\longrightarrow\Phi,\label{eq:phase}\\
 \delta_n&=K^2/n^2+2K^2\Phi/n^3+o(n^{-3}).\label{eq:loss}
\end{align}
The cluster set of $N(e)-K/\sqrt e$ as $e\downarrow0$ is $[\Phi,\Phi+1]$.
\end{theorem}

\sub{An integral and a local quadrature error}
Write $u=t-t_*$, $\alpha=w''(s_*)/(2b'(s_*)^2)$ and
$h(t)=\alpha u^2+\beta u^3+O(u^4)$. The limit
\[
 J=\lim_{e\downarrow0}\left(\int_0^T\frac{\dd t}{q_e(t)}
                                  -\frac{K}{\sqrt e}\right)
\]
exists. Indeed, on a small symmetric interval about $t_*$, set $Q=e+\alpha u^2$. The identity
\[
 \frac1{q_e}=\frac1Q-\frac{\beta u^3}{Q^2}+O(1)
\]
has a uniform remainder bounded by a constant times $u^4/Q^2+u^6/Q^3$. This follows by expanding the reciprocal once with its exact quadratic remainder and using $q_e\ge Q/2$. The odd term integrates to zero. The integral of $1/Q$ on the real line equals $K/\sqrt e$. Its tails and the remaining bounded terms converge by dominated convergence.

For a complete step from $x$ to $y=f_e(x)\ge0$ put
\[
 r_e(x)=\int_y^x\frac{\dd t}{q_e(t)}-1
                          -\frac12\log\frac{q_e(x)}{q_e(y)}.
\]
There is a constant $M$ independent of small $e$ such that
\begin{equation}\label{eq:defect}
                    |r_e(x)|\le M(x-y).
\end{equation}
Near $t_*$ we have $|q'_e|<1/2$, bounded $q''_e$ and $(q'_e)^2=O(q_e)$. With $p=q_e(x)$, the ratio $q_e(x-vp)/p$ equals $1-vq'_e(x)+O(p)$ uniformly for $0\le v\le1$. Reciprocal integration and half the log ratio both give the same linear correction $q'_e(x)/2$. Away from $t_*$, compactness and strict monotonicity of $f_0$ keep complete steps a positive distance from the zero of $h$ for sufficiently small $e$. Their lengths have a positive lower bound. This proves \eqref{eq:defect}.

\newpage
\sub{The two endpoint orbits}
Let $x_j=f_0^j(T)$ and $y_j=f_0^{-j}(0)$. The inverse is taken on the increasing branch below $t_*$. It exists because $f_0(0)<0$ and $f_0(t_*)=t_*$. The two sequences approach $t_*$ from opposite sides. Define
\[
 \mathcal R=\sum_{j=0}^\infty r_0(x_j)+\sum_{j=1}^\infty r_0(y_j).
\]
For the second sum the step starts at $y_j$ and ends at $y_{j-1}$. Both sums converge absolutely by \eqref{eq:defect}, and discarding all but the first $m$ terms on either side costs at most $M(x_m-y_m)$.

\begin{proof}[Proof of Theorem~\ref{th:phase}]
At $e=\delta_n$ all $n$ steps are complete. Fix $m$ and let $n>2m$. By continuity of forward and inverse iteration, the first and last $m$ errors converge to the corresponding terms of $\mathcal R$. The intervening absolute error sum has upper limit at most $M(x_m-y_m)$ by telescoping the lengths. Letting $m$ tend to infinity gives convergence of the full sum. Summing the defining identity of $r_e$ now yields
\begin{equation}\label{eq:orbits}
 \boxed{\displaystyle \Phi=J-\frac12\log\frac{h(T)}{h(0)}-\mathcal R.}
\end{equation}
Inverting $K/\sqrt{\delta_n}=n-\Phi+o(1)$ proves \eqref{eq:loss}. On each interval $[\delta_n,\delta_{n-1})$ the residual $n-K/\sqrt e$ increases continuously. Its value at the left endpoint tends to $\Phi$ and its right limit tends to $\Phi+1$. This proves the cluster-set claim.
\end{proof}

\sub{Relation to earlier work}
The inverse-square-root delay at a quadratic saddle-node and its changes under degeneracy have a substantial literature \cite{Kuehn}. In discrete time, D\'iaz, Rios and Viana describe transition thresholds and limiting phase maps \cite[Section 2]{DRV}. An account of the complex analytic Lavaurs scaling appears in \cite[pp.~268--269]{Astorg}. These precedents motivate our use of the passage coordinate. We make no priority claim for the exponent or for the existence of a phase in general dynamics.

In particular, \cite[Section 2.2]{DRV} uses a fractional time in $[0,1]$ between successive parameter thresholds. Eynard-Bontemps and Navas \cite{EN} study residues and conjugacy of real parabolic germs at finite differentiability. Here the parameter enters additively and the measured quantity is the loss for passage between two prescribed endpoints. Section~\ref{sec:criterion} isolates the symmetric remainder that determines whether this loss has a constant second coefficient.

Equation~\eqref{eq:orbits} uses only real derivatives and retains both finite endpoints. This is useful for the optimization problem because a full final step is exact at the threshold. An arbitrary tolerance can leave part of that step unused. The next sections make this distinction quantitative, including explicit constants for a family of calibration paths.

\newpage
\sub{An exact check by fractional linear iteration}
The next family makes the endpoint contribution visible without any statistical input. Let $S=3/4$, $x=s+1/4$ and
\[
 b(s)=3+x,\qquad a(s)=\frac{x}{1+x},\qquad -1/2\le x\le1 .
\]
The minimum width is $D=3$ at $x=0$, since $w-3=x^2/(1+x)$. Both derivatives are positive, $\operatorname{osc}a=3/2$, and $B_0=1$ suffices. The coordinate in Lemma~\ref{lem:hit} is $t=x+1/2$. A step in $x$ sends
\[
 x\longmapsto \frac{x}{1+x}-e.
\]
The first threshold is $\delta_1=1$, since $h(0)=1/2$. In particular the oscillation of $a$ alone does not give the one-entry loss.

For $e=\delta_n$ and $n$ large write $e=2(1-\cos\theta)$, $0<\theta<\pi/3$.
With $u=(x+e/2)/\sin\theta$ the update becomes
\[
 u\longmapsto\frac{u\cos\theta-\sin\theta}{u\sin\theta+\cos\theta}.
\]
Writing $u=\cot\varphi$ with $0<\varphi<\pi$ advances the angle by $\theta$. There is no wrap before the terminal point because the denominator is $1+x>0$. The exact passage from $1$ to $-1/2$ gives
\[
 n\theta=\pi-\arctan\frac{\sin\theta}{1+e/2}
               -\arctan\frac{\sin\theta}{1/2-e/2}.
\]
The two angles subtracted are $\theta+O(\theta^3)$ and $2\theta+O(\theta^3)$. Thus $\theta=\pi/(n+3)+O(n^{-4})$ and
\[
 \delta_n=\frac{\pi^2}{(n+3)^2}-\frac{\pi^4}{12(n+3)^4}+O(n^{-5}).
\]
This gives $K=\pi$ and $\Phi=-3$ independently of \eqref{eq:orbits}. We can also check the cancellation in \eqref{eq:orbits} directly. At zero loss a step $x\mapsto y=x/(1+x)$ has
\[
 r_0(x+1/2)=\tfrac12\log\frac{1+x}{1+y}.
\]
The sums telescope to $\mathcal R=\tfrac12\log(2/(1/2))=\log 2$, and both endpoint values of $h$ equal $1/2$. To compute $J$, integrate
\[
 \frac{1+x}{x^2+ex+e}=\frac{2x+e}{2(x^2+ex+e)}
             +\frac{1-e/2}{(x+e/2)^2+e-e^2/4}.
\]
The log term tends to $\log 2$. The second term integrates on the line to $\pi/\sqrt e+O(\sqrt e)$ and its two tails tend to $1+2$. Thus $J=\log 2-3$ and the same $\Phi=-3$ follows.

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}\toprule
$n$&16&64&256&1024\\\midrule
$n^3(\delta_n-\pi^2/n^2)$&$-45.559$&$-55.330$&$-58.217$&$-58.966$\\\bottomrule
\end{tabular}
\end{center}
The entries approach $-6\pi^2\approx-59.218$. The script \texttt{endpoint.py} brackets the first hit by integer arithmetic with a dyadic step of $2^{-76}$. The angle formula is not used in that computation.

\newpage
\sub{When does the second coefficient exist?}\label{sec:criterion}
Retain the hypotheses of Theorem~\ref{th:phase} except that $a,b$ need only be $C^3$. Write $H(u)=h(t_*+u)$ and fix $0<d<\min(t_*,T-t_*)$ sufficiently small. Define
\[
 g(u)=\frac{H(u)+H(-u)-2\alpha u^2}{u^3},\qquad
 F(r)=\int_r^d g(u)\frac{\dd u}{u}\qquad(0<u,r\le d).
\]
Taylor expansion gives $g(u)=o(1)$.

\textbf{Proposition.} The sequence $n^3(\delta_n-K^2/n^2)$ has a finite limit if and only if $F(0+)$ exists and is finite. Ordinary improper convergence suffices. In that case all conclusions of Theorem~\ref{th:phase} and formula~\eqref{eq:orbits} hold.

\begin{proof}
The defect estimate and the convergence of the summed defects in Section~3.2 use only two derivatives and quadratic contact. Set $r=\sqrt{e/\alpha}$, $Q=e+\alpha u^2$. In the reciprocal expansion around $Q$, the remainder after the term $-(H(u)-\alpha u^2)/Q^2$ is $O(u^6/Q^3)=O(1)$ and has a pointwise limit off zero. Pair the two sides of the minimum. Dominated convergence for the remainder, outer intervals and quadratic tails gives a constant $J_d$ with
\[
 \int_0^T\frac{\dd t}{q_e(t)}-\frac K{\sqrt e}
 =J_d-\alpha^{-2}\int_0^d g(u)\frac{u^4}{(u^2+r^2)^2}\frac{\dd u}{u}+o(1).
\]
The integral equals $F(r)+o(1)$. Indeed after $u=rv$ the difference kernel against $\dd v/v$ is bounded by $v^4$ below one and $2/v^2$ above one. Extend $g$ by zero beyond $d$ and apply dominated convergence to $g(rv)$ times this kernel.

At $r_n=\sqrt{\delta_n/\alpha}$ the step identity therefore gives
\[
 n-K/\sqrt{\delta_n}=C_d-\alpha^{-2}F(r_n)+o(1),
 \quad C_d=J_d-\tfrac12\log(h(T)/h(0))-\mathcal R .
\]
Since $F(r)=O(1+|\log r|)$, we have $n\sqrt{\delta_n}\to K$ and $r_n/r_{n+1}\to1$. Between successive radii the variation of $F$ is bounded by $\|g\|_\infty\log(r_n/r_{n+1})=o(1)$. This proves necessity along the full continuum as well as sufficiency, since the scaled loss difference factors as
\[
 n^3(\delta_n-K^2/n^2)=(n-K/\sqrt{\delta_n})(n\sqrt{\delta_n})(n\sqrt{\delta_n}+K).\qedhere
\]
\end{proof}

\textbf{A sufficient condition and a counterexample.} If the modulus of continuity $\omega$ of $H'''$ satisfies $\int_0^d\omega(u)\dd u/u<\infty$, Taylor's formula gives $|g(u)|\le\omega(u)/3$, so the criterion holds. For a failure take $b(s)=2+s$, $a(s)=s-H(s)$ on a sufficiently small symmetric interval, $B_0=1$, and
\[
 H(s)=s^2+|s|^3/\log(1/|s|),\qquad H(0)=0.
\]
The perturbation has derivatives of orders $j\le3$ of size $O(|s|^{3-j}/\log(1/|s|))$ off zero, hence extends in $C^3$. Here $D=2$, $a'>0$ and both budget inequalities hold by shrinking $S$. Now $F(r)=2\log\log(1/r)+O(1)$, so
$n^3(\delta_n-\pi^2/n^2)=-4\pi^2\log\log n+O(1)$ by the displayed identity and $n\sqrt{\delta_n}=\pi+O((\log\log n)/n)$.

The same construction distinguishes cancellation from bounded oscillation. Write $z=\log(1/|s|)$ and multiply the perturbation by either $\sin z$ or $\sin(\log z)$. The derivative estimates persist since the first three derivatives of each multiplier in $z$ are bounded for $z>1$. Substitution gives $F(r)=2\int_{\log(1/d)}^{\log(1/r)}m(z)\dd z/z$ for multiplier $m$. For $\sin z$ this converges conditionally by Dirichlet's test and comparison on successive half periods. For $\sin(\log z)$ it is a constant minus $2\cos(\log\log(1/r))$. Thus even a bounded scaled loss difference need not converge.

\newpage
\sub{Two derivatives and an integral test}\label{sec:two}
Retain the assumptions of Section~\ref{sec:criterion} with $C^2$ endpoints in place of $C^3$. Write $P(u)=H(u)-\alpha u^2$. The distinction between $P$ and its even part matters. Consider the conditions
\begin{equation}\label{eq:energy}
 \sup_{0<u<d}|g(u)|<\infty,\qquad
 \int_{-d}^d\frac{P(u)^2}{|u|^6}\dd u<\infty .
\end{equation}
Both hold if $P(u)=O(|u|^3)$, including when the cubic coefficient has no limit.

\textbf{Proposition.} Under \eqref{eq:energy} the criterion and conclusions of Section~\ref{sec:criterion} concerning existence of the second coefficient remain valid. If only the integral condition holds, the same equivalence holds with $F(r)$ replaced by
\[
 A(r)=\int_0^d g(u)\left(1+(r/u)^2\right)^{-2}\frac{\dd u}{u}.
\]

\begin{proof}
First, with no assumption beyond the stated $C^2$ hypotheses, put
$I(x)=\int_0^T (K^2/x^2+h(t))^{-1}\dd t$ and $x_n=K/\sqrt{\delta_n}$.
Since $h(t)\ge c(t-t_*)^2$ for some $c>0$, differentiation followed by $v=x(t-t_*)$ gives
\[
 I'(x)=2K^2\int_{-xt_*}^{x(T-t_*)}
 \frac{\dd v}{(K^2+x^2H(v/x))^2}
 \longrightarrow 2K^2\int_\R\frac{\dd v}{(K^2+\alpha v^2)^2}=1 .
\]
The bound with $c$ replacing $\alpha$ permits dominated convergence, and $K=\pi/\sqrt\alpha$. By Section~3.2, $I(x_n)-n$ converges to $\frac12\log(h(T)/h(0))+\mathcal R$. Thus $x_{n+1}-x_n\to1$ by the mean value theorem, and $x_n/n\to1$. On these gaps the oscillation of $I(x)-x$ tends to zero. The factorization in Section~\ref{sec:criterion} now gives equivalence of a finite second coefficient and convergence of $I(x)-x$ on the whole half-line.

With $e=K^2/x^2$, $Q=e+\alpha u^2$, the exact reciprocal remainder $P^2/(Q^2(Q+P))$ is dominated by a constant times $P^2/|u|^6$. Hence the integral condition alone gives $I(x)-x=J_d-\alpha^{-2}A(\sqrt{e/\alpha})+o(1)$ as before.

Suppose also that $g$ is bounded. Put $R=\log(d/r)$, $B(R)=F(de^{-R})$ for $R\ge0$ and $B=0$ for $R<0$. Then $B$ is Lipschitz. Integration by parts gives
\[
 A(de^{-R})=(k*B)(R),\quad k(v)=\frac{4e^{-2v}}{(1+e^{-2v})^3},
 \qquad \int_\R k=1 .
\]
If $B$ converges, so does its average with the same limit. Conversely, $k$ has finite first absolute moment, so $|B-k*B|$ is bounded by that moment times the Lipschitz constant. Convergence of the average therefore implies boundedness of $B$. The substitution $t=e^{-2v}$ in the Fourier integral with factor $e^{-i\xi v}$ gives
$\widehat k(\xi)=\Gamma(1+i\xi/2)\Gamma(2-i\xi/2)$ by the beta integral, with no real zeros. Apply the Wiener--Pitt theorem \cite{Kor} to $B$ minus the limiting average. Lipschitz continuity supplies slow oscillation. This gives the required convergence.
\end{proof}

\newpage
\sub{Testing both hypotheses separately}
Use $b(s)=2+s$, $a(s)=s-H(s)$, $B_0=1$ and a small symmetric interval as in Section~\ref{sec:criterion}. Here $u=s$, $\alpha=1$ and $K=\pi$. In each example $H=s^2+o(s^2)$ and $H'(s)\to0$, so after shrinking the interval all order, budget and minimum assumptions hold.

\textbf{An asymmetric perturbation.} Let $P(s)=\operatorname{sgn}(s)|s|^{5/2}$, with $P(0)=0$. This function is $C^2$. Although $g=0$ and $F=0$, the squared remainder in \eqref{eq:energy} has a logarithmically divergent integral. In fact, with $Q=e+u^2$ and $0<u<d<1/2$,
\[
 \frac{1}{Q+u^{5/2}}+\frac{1}{Q-u^{5/2}}-\frac2Q
 =\frac{2u^5}{Q(Q^2-u^5)} .
\]
On $[\sqrt e,d]$ this equals $(2/u)(1+O(e/u^2+u))$ uniformly, by factoring out $u^6$ from the denominator. The integrated error is bounded. Below $\sqrt e$ use $4u^5/e^3$ as an upper bound. The quadratic tails and the outer intervals have finite limits. Thus
\[
 I(x)-x=2\log x+O(1),\qquad
 n^3(\delta_n-\pi^2/n^2)=4\pi^2\log n+O(1).
\]
Indeed $n-x_n=2\log x_n+O(1)$ gives $x_n=n+O(\log n)$, so the last two factors of the identity in Section~\ref{sec:criterion} have product $2\pi^2+O((\log n)/n)$. The even part alone misses a positive contribution from the square of the odd part.

\textbf{A rapidly oscillating perturbation.} Now let $z=\log(1/|s|)$ and take
\[
 P(s)=|s|^3 z\sin(z^2),\qquad P(0)=0 .
\]
The first two derivatives off zero are $O(|s|^2 z^2)$ and $O(|s|z^3)$, so $P$ extends in $C^2$. The integral in \eqref{eq:energy} is finite by comparison with $\int_0^d\log^2(1/u)\dd u$, but $g$ is unbounded. Write $c=\log(1/d)$ and $R=\log(d/r)$. Direct integration yields
\[
 B(R)=\cos(c^2)-\cos((R+c)^2),\qquad R\ge0 .
\]
This has no limit. Yet $A(de^{-R})\to\cos(c^2)$. Indeed integration by parts still gives $k*B$ since $B$ is bounded, locally absolutely continuous and its derivative grows at most linearly. The constant on the positive half-line contributes $\cos(c^2)+o(1)$. For the cosine one may extend the oscillation to the whole line with error at most $\int_R^\infty k(v)\dd v$. Its convolution is then the real part of
\[
 e^{i(R+c)^2}\int_\R k(v)e^{iv^2}e^{-2i(R+c)v}\dd v ,
\]
which tends to zero by the Riemann--Lebesgue lemma. The second coefficient therefore exists. Together the examples show that dropping either hypothesis can break the equivalence with the ordinary improper integral, in opposite directions.

\textbf{Numerical illustration.} With $S=1/16$, \texttt{stress.py} bisects the first-hit threshold using floating-point iteration. At $n=32768,65536$ the asymmetric example gives $n-x_n-2\log n$ about $-41.52468,-41.52506$, respectively. In the oscillatory case $n-x_n$ is about $-31.29812,-31.28892$. These samples do not establish convergence.

\newpage
\sect{Conditional Gaussian application}\label{sec:application}
Let $v$ range over the closed unit disk. For parameters $(p,u)$ and a setting $H$, observe
\[
 Y=\operatorname{diag}(1+p,\sqrt{20}(1+H))v+Z,\qquad Z\sim N(0,I_2),
\]
and estimate $((1-u)v_1+(1+u)v_2)/\sqrt{2(1+u^2)}$ under squared loss. A least favorable prior maximizes Bayes risk. For background on the structure of such priors see \cite{Dytso}. The fixed-parameter six-point example is described in \cite{P1}. The following additional hypotheses specify precisely the numerical input for this application.

\sub{Boundary hypothesis}
On $[-.0008,.0008]^2$ assume that the component containing $H=0$ with a unique six-atom least favorable prior is $A(p,u)<H\le B(p,u)$. Both boundary functions are $C^4$ and decreasing in both coordinates. We restrict the setting to this component. A separate calibration measurement is
\[
 z(s)=(-s,ks-30s^2+b_0),\quad |s|\le S=.00018,\qquad
 |k-2.444|\le10^{-4},\quad |b_0|\le10^{-8}.
\]
All true pairs within coordinatewise error $.0001$ of $z(s)$ are admissible. These rectangles are contained in the square. With $\eta=(.0001,.0001)$ the robust endpoints are exactly
\[
 a(s)=A(z(s)-\eta),\qquad b(s)=B(z(s)+\eta).
\]
The table is designed for known $(k,b_0)$ and the encoder observes $s$. We take $B_0=.007$. No distribution is imposed on the calibration error.

Let $P_a,P_b$ denote the supplied degree-20-per-axis Chebyshev polynomials restricted to the corresponding paths. For each of $a-P_a$ and $b-P_b$ assume the following bounds on the absolute derivatives with respect to $s$.
\begin{center}
\begin{tabular}{@{}lccccc@{}}\toprule
Order&0&1&2&3&4\\\midrule
Bound&$10^{-18}$&$1.18\,10^{-12}$&$8.1\,10^{-6}$&$58.3$&$5.3\,10^8$\\\bottomrule
\end{tabular}
\end{center}
Theorem~\ref{th:finite} assumes the support assertion and the full derivative table. The direct counts in Section~7.1 require the robust interval interpretation and the order-zero column only. Sections 2 and 3 are independent of all Gaussian data. The support assertion requires a global risk comparison on the disk. Appendix A gives a sufficient set of inputs for the derivative bounds. The stand-alone verifier starts at this table and the polynomial coefficients. A uniform value bound alone cannot justify differentiating a fitted curve. The fixed-parameter example alone does not imply the boundary hypothesis.

\newpage
\sub{Uniform consequences of the inputs}
Let $W=P_b-P_a$. Interval evaluation as detailed in Section~\ref{sec:check} gives
\begin{align*}
 |w'|&<.011,&52<w''&<53,& |w'''|&<2880,\\
 .43<b'&<.48,&117<b''&<119,&|b'''|&<4600,\\
 2020<W'''&<2038,&|W^{(4)}|&<25000,&D&>.66.
\end{align*}
The bounds on $w'(0)$ and $w''$ place the unique minimum at $-28\,10^{-6}<s_*<-3\,10^{-6}$. In particular, $a'=b'-w'>0$ and $\operatorname{osc}a<.491(2S)<2B_0$. Put
\[
 L=S+s_*,\quad R=S-s_*,\quad A_2=w''(s_*)/2,\quad
 v_0=b'(s_*),\quad u_0=b''(s_*),\quad c=W'''(s_*)/6 .
\]
Here $.00015<L<R<.00021$. Use the computable correction
\begin{equation}\label{eq:offset}
 C=-\frac{v_0}{A_2}\left(\frac1L+\frac1R\right)
  +\left(-1+\frac{u_0}{A_2}-\frac{v_0c}{A_2^2}\right)\log(R/L).
\end{equation}
In particular $c$ uses the predictor. The error analysis below accounts for this choice.

\begin{theorem}[Uniform finite bounds]\label{th:finite}
Under the boundary hypothesis, every indicated calibration path satisfies $|\Phi-C|<.166$. For $0<e\le10^{-10}$ and $X=K/\sqrt e+C$,
\[
 X-.195<N(e)<X+1.195.
\]
For every integer $n\ge28000$,
\begin{equation}\label{eq:finite}
 \left(\frac K{n-C+.181}\right)^2<\delta_n<
 \left(\frac K{n-C-.181}\right)^2.
\end{equation}
\end{theorem}
\begin{center}
\small
\begin{tabular}{@{}lll@{}}\toprule
Path & $K$ & $C$\\\midrule
Reference & $[.2769427455,.2769428311]$ & $[-191.945004,-191.944883]$\\
Whole family & $[.27557,.27826]$ & $[-196.842,-189.090]$\\\bottomrule
\end{tabular}
\end{center}
The reference parameters are $(k,b_0)=(2.444,0)$. On that path
$-29.46878<2K^2\Phi<-29.41786$. Each path has its own $D$. The whole-family bounds apply separately to every path, with a codebook chosen for that path.

\newpage
\sect{Finite error analysis}
\sub{From discrete steps to an integral}
All estimates in this section assume $0<e\le10^{-10}$. Write $q=q_e$. The chain rule, $w'(s_*)=0$ and $w-D\ge26(s-s_*)^2$ yield
\[
 |q'|<.026,\qquad 0<q''<310,\qquad (q')^2\le610q .
\]
Indeed $q'=w'/b'$ and $q''=w''/(b')^2-w'b''/(b')^3$. For one complete step put $p=q(x)$, $z(v)=q(x-vp)/p-1$, $0\le v\le1$. Then, with $m=.974$ and $V=610(1.026)$,
\[
 |z|\le.026v,\quad 0\le R(v):=z(v)+vq'(x)\le155v^2p,
 \quad z(v)^2\le Vv^2p .
\]
In the definition of $r_e$ the terms linear in $q'(x)$ cancel, leaving
\[
 -\int_0^1R(v)\dd v+\int_0^1\frac{z(v)^2}{1+z(v)}\dd v
 +\frac{R(1)}2+\frac{\log(1+z(1))-z(1)}2 .
\]
Put $\xi=z(1)$ and $M_+=1.026$. Since $0\le z''\le310p$, we have
$0\le v\xi-z(v)\le155pv(1-v)$. Integrating gives
$0\le R(1)/2-\int_0^1 R\le155p/6$.
Replacing $z^2$ in the numerator by $v^2\xi^2$ costs at most
$\eta p=2(.026)155p/(12m)$ since $|z|+|v\xi|\le.052v$.
The resulting integral lies between $\xi^2/(3M_+)$ and $\xi^2/(3m)$.
The half-log remainder equals $-\frac12\int_0^\xi t/(1+t)\dd t$, between
$-\xi^2/(4m)$ and $-\xi^2/(4M_+)$. Thus
\[
 \frac{|r_e(x)|}p\le\frac{155}6+\eta+
 V\max\left\{\frac1{3m}-\frac1{4M_+},\frac1{4m}-\frac1{3M_+}\right\}<90 .
\]
Summing over disjoint steps gives at most $90(.48)(2S)=.015552$.

Let $t_f$ be the final starting point. Then $t_f\le q(t_f)<1.2\,10^{-6}<.43L$, so $q$ decreases on $[0,t_f]$ and $0<\int_0^{t_f}dt/q(t)\le1$. This last segment contributes an unused fraction $\theta\in[0,1)$ of a step. Replacing $q(t_f)$ by $q(0)$ in the half-log costs at most $.026/(2m)<.014$. With $y=s-s_*$,
\[
 |w-D-A_2 y^2|\le480|y|^3.
\]
At either endpoint the relative error in replacing $q$ by $A_2y^2$ is bounded by $\gamma=480(.00021)/26+10^{-10}/(26(.00015)^2)$ relative to $A_2y^2$. Thus the half-log differs from $\log(R/L)$ by at most $\gamma/(1-\gamma)<.005$ after the endpoint replacement. We have proved
\[
 N(e)=\int_0^T\frac{\dd t}{q(t)}-\log(R/L)+\theta+E,
 \qquad |E|\le .015552+.014+.005.
\]
At a threshold all steps are complete, $\theta=0$, and the $.014$ term drops out.

\newpage
\sub{The finite part of the integral}
Write $P=w-D-A_2y^2$, $Q=e+A_2y^2$, $\beta=b'(s)$. On $[-L,R]$ both $Q$ and $Q+P$ dominate $26y^2$. We integrate the approximation
\begin{equation}\label{eq:approx}
 \frac{\beta}{Q+P}\ \simeq\
 \frac{v_0}{Q}+\frac{u_0y}{Q}-\frac{v_0c y^3}{Q^2}.
\end{equation}
The following table gives upper bounds on absolute errors \emph{after} integration. Put $\ell=.00015$, $r=4.3\,10^{-7}$ and $d=2S$.
\begin{center}
\small
\begin{tabular}{@{}llr@{}}\toprule
Source & Bound & Upper value\\\midrule
Numerator remainder & $2300d/26$ & .03185\\
Cross term & $119(480)d/26^2$ & .03042\\
Reciprocal remainder & $.48(480)^2d/26^3$ & .00227\\
Predictor remainder & $.48(25000)d/(24\cdot26^2)$ & .00027\\
Boundary residual & $\frac{.48}{26^2}(2r(1.06\,10^9)/24+.0000324/r)$ & .08048\\
Tails & $2(.48)e/(3\cdot26^2\ell^3)$ & .01403\\
Odd terms & $.34(119/26+2(.48)340/26^2)e/(26\ell^2)$ & .00030\\\bottomrule
\end{tabular}
\end{center}
For the first three rows use Taylor's theorem on $\beta$, replace $\beta$ by $v_0$ in $-\beta P/Q^2$, and bound $\beta P^2/[Q^2(Q+P)]$. The fourth row uses the fourth derivative of $W$. For the fifth let $U=w-W$. Subtract its Taylor polynomial of degree two at the minimum. On $[-r,r]$ its cubic term integrates to zero against $Q^{-2}$. The remaining absolute error is bounded using $|U^{(4)}|\le1.06\,10^9$. On both outer pieces use $|U''|\le.0000162$ to bound the subtracted remainder by $.0000162 y^2$. This gives the two contributions shown.

The first term on the right of \eqref{eq:approx} integrates over the line to $K/\sqrt e$. Replacing the two tails by their values at zero loss gives the sixth bound. The odd terms cancel except on $[L,R]$. Putting $e=0$ there gives $(u_0/A_2-v_0c/A_2^2)\log(R/L)$, with the last error bound from $\log(R/L)<.34$.

\begin{proof}[Conclusion of Theorem~\ref{th:finite}]
The seven integral errors plus $.015552+.005$ sum to less than $.181$. At a general tolerance the extra $.014$ and the unused fraction give the stated bounds. At $e=10^{-10}$ the family bounds imply $N(e)<28000$. Invert the complete-step bounds at each $\delta_n$ to get \eqref{eq:finite}. At the limit the last two rows vanish and the remaining total is below $.166$. Now apply \eqref{eq:phase}.
\end{proof}

\newpage
\sect{Verification and interpretation}\label{sec:check}
\sub{A codebook and a lower bound}
For the reference path the interval calculation gives
\[
 .6689445798219466461<D<.6689445798219466502.
\]
At $e=10^{-6}$ a construction and a packing independently establish $N(e)=132$. The file \texttt{policy.csv} chooses the adjusted left endpoint using an upper bound for $a$ at the right of each cell. A lower bound for $b$ at the left of the cell accommodates the upper enclosure of $D$ minus $e$. Both tests apply throughout the cell by monotonicity. The shifts are relative to a nominal left endpoint of $-.23426$. The file \texttt{packing.csv} uses a lower enclosure of $D$ minus $e$ to enlarge the admissible endpoint intervals. Even these 132 enlarged intervals are pairwise disjoint. Thus seven bits cannot suffice, and eight bits suffice.

\begin{center}
\begin{tabular}{@{}rrl@{}}\toprule
Bits&Levels&Enclosure of optimal width loss\\\midrule
16&65,536&$[1.7753234,1.7753441]\,10^{-11}$\\
20&1,048,576&$[6.9730218,6.9730310]\,10^{-14}$\\
30&1,073,741,824&$[6.65242,6.65244]\,10^{-20}$\\\bottomrule
\end{tabular}
\end{center}
These enclosures use \eqref{eq:finite} with the computed error before rounding to $.181$. They concern the loss relative to the same unknown $D$. A tiny relative-to-optimum gap does not determine $D$ to that absolute precision.

\sub{What the verifier computes}
The two coefficient arrays are in increasing tensor order for $T_i(1250p)T_j(1250u)$, $0\le i,j\le20$, with integer scale $10^{32}$. The last coordinate of each block of length five or seven is the gain. Nested Clenshaw recurrence in interval polynomial arithmetic gives the path coefficients in $s/S$. Each convolution rounds its lower endpoint down and its upper endpoint up. Differentiation and Horner evaluation then use rational arithmetic. The derivative allowances in Section~\ref{sec:application} are added separately.

For the reference path interval Newton steps use $52<w''<53$. The interval for $D$ follows by evaluating the width near the enclosed stationary point and allowing for the quadratic displacement. The verifier bounds $\pi$ by the alternating series for $4(\arctan(1/2)+\arctan(1/3))$, square roots by integer squares, and logarithms by the odd series in $-s_*/S$. It reports the actual outward bounds before rounding for print. The verifier uses the Python standard library. Only the optional illustration generator uses a PDF graphics library.

\newpage
\sect{Scope and further tests}
The support region is a statistical input. The table problem asks how many translations preserve membership in that region. Section 3 also applies to other intervals meeting its hypotheses.

\sub{Two direct counts under weaker assumptions}
Keep the support interpretation and the order-zero bounds only. On the reference path let $\epsilon=10^{-18}$ and $s_0=-.0000150875018$. Since $W''>52$, enclose $D$ by rounding outwards from
\[
 [W(s_0)-W'(s_0)^2/104-2\epsilon,\ W(s_0)+2\epsilon]
 \subseteq [D_-,D_+] .
\]
For $e=10^{-6},10^{-10}$, \texttt{direct.py} covers $[-S,S]$ with cells $[y,x]$ on a grid of spacing $S/10^{14}$. It chooses an upper bound $h$ for $P_a(x)+\epsilon$ with $|h+.23426|<.007$ and checks $h+D_+-e\le P_b(y)-\epsilon$. Both polynomials increase, so $h$ works throughout. For a separate decreasing sequence it checks at consecutive points $x>y$ that
$P_b(y)+\epsilon-D_-+e<P_a(x)-\epsilon$.
Thus the admissible intervals are pairwise disjoint. The cover and packing sizes agree at 132 and 27,503 respectively. These tests use no derivative errors for the true endpoints. As a separate check at $10^{-10}$, \texttt{fullcheck.py} expands the original Chebyshev arrays by forward recurrence, retaining all powers through degree 60. It checks the bounds on $D$ by a curvature estimate and verifies every cell and packing point by exact integer evaluation. Both computations assume the same coefficients and value errors.

The distinction between table size and integer stopping time matters in using the expansion. For the reference path, $K/\sqrt e$ alone is about 27,694 at $e=10^{-10}$. Including the endpoint correction and the finite error bound singles out 27,503. Indeed the printed $K,C$ bounds give $27502.1345<N(e)<27503.5333$ at $10^{-10}$. For smaller $e$ the uncertainty in $K$ is magnified. The exact-coefficient interval has length 1.39, whereas a numerical enclosure of the same expression can span many integers.

The calibration path in Figure 1 is a mathematical example. We have assumed exact reading of $s$, a known path, and an exact shared table. An implementation with rounded thresholds or an uncertain path index needs additional margins. The family estimates do not furnish a single universal table for unknown paths.

\sub{Reproducibility statement}
The \texttt{anc/} directory provides the coefficient file, a stand-alone exact-arithmetic verifier, a witness packing, a feasible policy and loss bounds. The accompanying root records are inputs to the transfer calculation. The verifier does not certify the support count from Gaussian integrals. Appendix A derives the derivative table from additional root estimates. Theorem~\ref{th:phase} is independent of that numerical input.

From the extracted source root run \texttt{python3 anc/replay.py} to reproduce eleven files byte for byte and test rejection of altered inputs. The two files \texttt{cover10.csv} and \texttt{pack10.csv} give the full witnesses at loss $10^{-10}$.

\smallskip
{\small\textbf{Disclosure.} AI assistance was used in mathematical development, drafting and code generation.}

\newpage
\appendix
\sect{Transfer from boundary roots to path derivatives}
This appendix describes a sufficient set of upstream inputs for the derivative table. The script \texttt{transfer.py} checks the polynomial bounds, recorded contraction data and derivative recurrence. The analytic estimates below are mathematical inputs to that script. It is adapted from the path analysis in the research archive. The calculation of the Gaussian roots and the global comparison of risks remain upstream assumptions.

\sub{Critical equations and real input bounds}
Use $j=3,4$ antipodal pairs for the lower and upper boundary respectively. Represent the positive member of each pair by
$V(t)=(1-t^2,2t)/(1+t^2)$. The last pair has zero mass. The unknown vector consists of the $j$ locations, $j-2$ independent pair masses, and $H$. The penultimate mass completes the sum to one. For either sign, let $m$ be the observation mean, $g$ a standard Gaussian vector, $L=\exp(m^\top g-m^\top m/2)$ and $A_v=(1-u,1+u)v$. Write $G$ for the weighted average of $A_v$ with weights given by mass times $L$, and $D_v=A_v-G$.

With stationarity values $S_i$ and risks $R_i$, use $F=(S_1,\ldots,S_j,R_2-R_1,\ldots,R_j-R_1)$. The last pair tests an additional contact while carrying zero mass. The risk and stationarity integrands, averaged over signs and integrated in $g$, are
\[
 LD_v^2/2,\qquad L\{D_v^2(g-m)^\top m_t/2+D_v(A_v)_t\}.
\]
The stationarity derivative holds the rule fixed. A common positive scaling of the risk has been suppressed.

Let $p(s)$ be the full polynomial predictor and $Y(s)$ the upstream degree-eight-per-axis preconditioner. For a vector $v$ of root corrections define
\[
 \mathcal T(s,v)=v-Y(s)F(s,p(s)+v),\qquad d(s)=\mathcal T(s,d(s)).
\]
Use the maximum norm and its induced operator norms. On the real tube $\|v\|\le10^{-17}$ the inputs are
\begin{gather*}
 \|\mathcal T(s,0)\|\le6.6\,10^{-19},\quad
 \|\mathcal T_v\|\le.019,\quad \|\mathcal T_{vv}\|\le2\,10^{15},\\
 \|d\|\le6.7\,10^{-19},\qquad
 \|\mathcal T(s,0)_{\rm last}\|+Q_{\rm root}\|d\|<1.13\,10^{-19}.
\end{gather*}
For the last line use the individual row displacement and contraction $Q_{\rm root}$ of each certificate. The absolute coefficient row norm of $Y$ is below $6\,10^6$. The second derivative bound uses the upstream mixed derivative bound $3.2\,10^8$. The records cover the entire square, including the real auxiliary intervals below. The check uses $E=\max_i |{\cal T}_i(s,0)|$ bounded by the largest recorded displacement. With this upper bound $\bar E$ it verifies $\bar E+Q_{\rm root}10^{-17}<10^{-17}$ and the reported radius $\bar E/(1-Q_{\rm root})$. The recorded partial derivatives of both boundary gains are negative. These checks assume the validity of the records and the identification of the roots with the support boundaries.

\newpage
\sub{Analytic estimates for a truncated integral}
Fix $s_c$ on the path and freeze $v=d(s_c)$. Write $r=|g|_2$ and $\rho=\min(1,32/r)$, taking $\rho=1$ at zero. Allow complex changes of size $10^{-4}\rho$ in $s$ and $10^{-6}\rho$ in $v$. Coefficient sums on $|s/S|\le2$ bound the location speeds by 3 and all other speeds by $.5$. The normalized path coordinates have modulus below one on $|s|\le.00028$. The gain predictor has modulus below $.44$. Each location has modulus below $.15$ and the active real masses exceed $.2$. For an independent mass predictor $\sum c_i(s/S)^i$ the lower bound subtracts $\sum_{i\ge1}2^i|c_i|$ and the path perturbation allowance from $c_0$. The bounds follow by applying the Chebyshev recurrence to absolute coefficients of the perturbation, with the triangle inequality at each multiplication.

The two mean components change by less than $.00031\rho$ and $.0044\rho$, using $|V'_1|<.63$, $|V'_2|<2.15$. Thus the exponent changes by less than $.17$ and the relative likelihood change is below $.21$. Each relative mass change is below $.01$. The posterior denominator has modulus at least $.77$ times its real central value, so $|G|<4$. For $r\le32$, each score is bounded using $10^5$ times the central likelihood and $\|m_t\|_1<16$. Integration of each central likelihood gives one on the full plane. Since $|T_i(z)|\le3^i$ for the Chebyshev basis on $|z|\le1$, the bound on $Y$ becomes $6\,10^6\,3^{16}$. The truncated map has bound $10^{22}$, or $10^{13}$ at real $s$. For $j$ directional derivatives in $v$, multiply by $(j10^6)^j$ using equal Cauchy radii.

Outside the cutoff the integrand is bounded by $10^{21}(1+r)e^{4r}$. For total derivative order at most four multiply by $24(4\,10^6)^4(r/32)^4$. With $r=32+y$ the Gaussian exponent obeys $-r^2/2+4r\le-384-28y$. Integration with radial factor $r$ costs less than $10^{-50}$. This argument uses shrinking complex radii in the tail.

\sub{Recovering derivative bounds}
Expand the truncated map to degree 88 in $s-s_c$. On the real interval of radius $3\,10^{-5}$ the remainder is below $10^{22}(.3)^{89}/.7$, times the directional factors above. For orders $j=0,\ldots,4$ in $v$ the resulting polynomial bounds are
\[
                 7\,10^{-19},\quad .020,\quad2.1\,10^{15},
                       \quad10^{33},\quad10^{40}.
\]
The last coordinate at order zero permits $1.2\,10^{-19}$. These bounds combine the real tube estimates for the first three entries with the real-center Cauchy estimates for the last two.

\newpage
\sub{Differentiating the fixed point}
For a degree-88 polynomial bounded by $M$ on that interval, the substitution $s=s_c+3\,10^{-5}\sin z$ produces a trigonometric polynomial bounded by $M\exp(88|\operatorname{Im}z|)$. To see this, multiply the Laurent polynomial in $\exp(iz)$ by its argument to power 88 and apply the maximum principle inside the unit circle. Use the reciprocal variable outside. Cauchy's formula on the circle of radius $i/88$ bounds the $i$th derivative at the center. Undoing the sine substitution gives multipliers
\[
      (1,3,5,6,7)_i\,(88/(3\,10^{-5}))^i,\qquad 0\le i\le4.
\]
For orders three and four the extra terms come from the first derivative and four times the second derivative, respectively. The polynomial matches the center derivatives of the truncated integral. Add the tail estimate to obtain mixed bounds $M_{ij}$, with $M_{01}=.019$ and $M_{02}=2\,10^{15}$ from the real inputs.

Let $d_i$ bound the $i$th derivative of the root correction and put $B_i=\sum_{j=0}^i \binom{i}{j}M_{i-j,j}d_1^j$ for $i\ge2$. Repeated differentiation allows the following choices:
\begin{align*}
 .981d_1&=M_{10},\qquad .981d_2=B_2,\\
 .981d_3&=B_3+3d_2(M_{11}+M_{02}d_1),\\
 .981d_4&=B_4+6d_2(M_{21}+2M_{12}d_1+M_{03}d_1^2)\\
 &\quad+3d_2^2 M_{02}+4d_3(M_{11}+M_{02}d_1).
\end{align*}
For the gain coordinate alone retain $.019d_i$ on the right and reduce the pure $s$-derivative term using the last-coordinate bound. This yields the derivative allowances in Section~\ref{sec:application}. The procedure bounds the derivative of the implicit correction without differentiating a pointwise error bound.

\end{document}